\documentclass[12pt]{article}

\usepackage{amsmath}
\usepackage{amssymb}
\usepackage{amsthm}
\usepackage{parskip}
\usepackage[hidelinks]{hyperref}

\makeatletter
\def\thm@space@setup{\thm@preskip=\parskip \thm@postskip=0pt}
\makeatother

\title{Powerful Numbers: An Investigation}
\author{Brandon Yoonsu Nam}
\date{June 2026 (Revised Dec 2026)}

\newtheorem{theorem1}{Theorem}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}{Proposition}
\newtheorem{maincor}{Corollary}
\newtheorem{conj}{Conjecture}

\begin{document}
\maketitle

\begin{abstract}
A positive integer is powerful if every prime in its factorization appears with an exponent of at least $2$. Erd\H{o}s conjectured that no three consecutive powerful numbers exist. Tsz Ho Chan proved that there are none of the form $x^3-1=p^3y^2$, $x^3$, $x^3+1=q^3z^2$ with primes $p,q$. We investigate the question for odd prime exponents $r$, namely three consecutive powerful numbers of the form $x^r-1=p^3y^2$, $x^r$, $x^r+1=q^3z^2$. We use factorization, Ljunggren's theorem, and a lemma of Cohn to prove that no such triple exists for any prime $r\equiv 1\pmod 4$. A corollary of this is that no such triple exists for any exponent $n\geq 3$ divisible by $3$ or a prime that is $1\pmod 4$. For primes $r\equiv 3\pmod 4$ with $r>3$, we show that any such triple must come from a solution of the Pell equation $u^2-rv^2=2$ if $r\equiv 7\pmod 8$ or $u^2-rv^2=-2$ if $r\equiv 3\pmod 8$, and we state this remaining case as a conjecture. 
\end{abstract}

\section*{Introduction}
The distribution of perfect powers has been studied for centuries. A fundamental question is: are $8$ and $9$ the only consecutive positive perfect powers? Catalan conjectured that they are. In 2002, Preda Mih\u{a}ilescu proved this conjecture \cite{mihailescu}. A reasonable extension is to study powerful numbers. A positive integer is powerful if every prime divisor appears with an exponent of at least $2$. It has been proved that there are infinitely many pairs of consecutive powerful numbers \cite{golomb}. So, one naturally asks whether there exist three consecutive powerful numbers. Erd\H{o}s conjectured that no three consecutive powerful numbers exist \cite{erdos}, and computational exploration agrees with him, but the problem remains open.

This paper is inspired by Tsz Ho Chan's \emph{A note on three consecutive powerful numbers} \cite{chan}, which proves that there are no three consecutive powerful numbers of the form
\[x^3-1=p^3y^2,\qquad x^3,\qquad x^3+1=q^3z^2,\]
with primes $p,q$ and positive integers $x,y,z$. We explore an extension of this problem from cubes to any odd prime exponent $r$:
\[x^r-1=p^3y^2,\qquad x^r,\qquad x^r+1=q^3z^2,\]
where $r$ is an odd prime.

A preliminary version of this work which proved the case $r\equiv 5\pmod 8$ was presented at MAA MathFest on August 7, 2026. Independently, Wenjun Ma \cite{ma} established nonexistence for exponents whose prime factors are all congruent to $5\pmod 8$ in a preprint posted on August 24, 2026.

In the present paper, we extend the result to all primes $r\equiv 1\pmod 4$. The case $r\equiv 5\pmod 8$ is proved with quadratic residues, and the case $r\equiv 1\pmod 8$ follows from an argument in mod $8$ and a lemma of Cohn \cite{cohn}. For $r\equiv 3\pmod 4,\ r>3$, we reduce the problem to the Pell equation $u^2-rv^2=\pm 2$ and we state the remaining case as an open problem.

\section{Preliminaries}

Formally, an integer $n\ge 1$ is powerful if $p^2\mid n$ for every prime $p$ for which $p\mid n$. Equivalently, if
\[ n=\prod_{k} p_k^{e_k}, \]
then every exponent satisfies $e_k\ge 2$. A basic fact is that every powerful number can be written uniquely as
\[
n=a^2 b^3,
\]
where $a\ge 1$ is an integer and $b$ is square-free.

We now present five lemmas that will be used in the proof of the main theorem. 
 
\begin{lemma}
The difference between squares is never $2$.
\end{lemma}
\begin{proof}
Every integer square is either $0$ or $1$ modulo $4$. Therefore, the difference of two squares cannot be $2$ modulo $4$.
\end{proof}
 
\begin{lemma}
For integers $x$ and $n$ with $|x|>1$ and $n>2$, the expression
\[
x^{n-1}+x^{n-2}+\cdots+x+1
\]
is a perfect square only for $(x,n)=(3,5)$ and $(x,n)=(7,4)$. In particular, for an odd prime $r$, the sum $x^{r-1}+\cdots+1$ is a perfect square only when $r=5$ and $x=3$. Moreover, the alternating sum $x^{r-1}-x^{r-2}+\cdots+1$ is never a perfect square for $x>1$.
\end{lemma}

\begin{proof}
The first claim is from Ljunggren \cite{ljunggren} (pp.~17--18), who proved it for the equivalent expression $\frac{x^n-1}{x-1}=x^{n-1}+\cdots+x+1$. For the second claim, $n=r$ is prime, so the solution $(7,4)$ is irrelevant.
For the last part, suppose $x^{r-1}-x^{r-2}+\cdots+1=y^2$ for some integers $x>1$ and $y$. Since $r-1$ is even, we have that
$$(-x)^{r-1}+\cdots+(-x)+1=x^{r-1}-x^{r-2}+\cdots+1=y^2,$$
so $(-x,r)$ is a solution with $|-x|>1$, implying that $(-x,r)\in\{(3,5),(7,4)\}$, which is impossible since $-x<0$.
\end{proof}

\begin{lemma}
Let $r$ be an odd prime.
If $x\equiv 1\pmod{r}$, then it is the case that $r\mid (x^{r-1}+\cdots+1)$, but $r^2\nmid(x^{r-1}+\cdots+1)$.
\end{lemma}

\begin{proof}
Suppose $x\equiv 1\pmod{r}$. Say $x=ry+1$ for some integer $y$. Then
\begin{align*}
x^{r-1}+\cdots+1
&= (ry+1)^{r-1}+\cdots+(ry+1)+1 \\
&\equiv \left(\binom{r-1}{1}(ry)+1\right)+\cdots+\left(\binom{1}{1}(ry)+1\right)+1 \pmod{r^2}  \\
&\equiv \frac{(r-1)(r)}{2}\ ry+r \pmod{r^2} \\
&\equiv r \pmod{r^2}.
\end{align*}
So $x^{r-1}+\cdots+1$ is divisible by $r$ but not $r^2$.
\end{proof}

\begin{lemma}
Let $r$ be an odd prime.
If $x\equiv -1\pmod{r}$, then it is the case that $r\mid (x^{r-1}-\cdots+1)$, but $r^2\nmid(x^{r-1}-\cdots+1)$.
\end{lemma}

\begin{proof}
Substituting $-x$ for $x$ in Lemma 1.3 gives the desired result.
\end{proof}

\begin{lemma}[Cohn \cite{cohn}, Lemma 2.2]
Let $r>3$ be a prime. The equation
\[
x^{r-1}+x^{r-2}+\cdots+x+1=rv^2
\]
has no solutions in positive integers $x,v$ with $x$ even.
\end{lemma}

\section{Main Theorem}

We study three consecutive powerful numbers of the form
\begin{equation}\label{my_first_eqn}
x^r-1=p^3y^2,\quad x^r,\quad x^r+1=q^3z^2
\end{equation}
with primes $p,q,r$, where $r$ is odd, and positive integers $x,y,z$. First we prove that the following proposition holds for every odd prime $r$.

\begin{prop}\label{setup_prop}
Let $r$ be an odd prime and suppose \eqref{my_first_eqn} holds. Then $x$ is even, and one of the following is true.

\begin{itemize}
\item \texttt{Case A:} $x\equiv 1\pmod r$, $x+1=u^2$ for some integer $u$, and \[q\mid x^{r-1}-x^{r-2}+\cdots+1.\]
\item \texttt{Case B:} $x\equiv -1\pmod r$, $x-1=u^2$ for some integer $u$, and \[p\mid x^{r-1}+x^{r-2}+\cdots+1.\]
\end{itemize}

\end{prop}

\begin{proof}
First note that since $v_2(4n+2)=1$, $4n+2$ is never powerful. Therefore, the numbers must be of the form $4n-1,4n,4n+1$. So $4n=x^r$ and $x$ is even. We have
\begin{equation}\label{my_second_eqn}
(x-1)(x^{r-1}+\cdots+1)=p^3 y^2\text{ and } (x+1)(x^{r-1}-\cdots+1)=q^3z^2.
\end{equation}
By the Euclidean algorithm, we have that
\begin{equation}\label{my_third_eqn}
\gcd(x-1,x^{r-1}+\cdots+1)=\begin{cases}
      r & x\equiv 1\pmod{r}, \\
      1 & \text{otherwise.} 
   \end{cases}
\end{equation}

Suppose that $x\not\equiv 1\pmod{r}$. Then $\gcd(x-1,x^{r-1}+\cdots+1)=1$. It follows that if $p\mid x-1$, since $p$ can't divide both $x-1$ and $x^{r-1}+\cdots+1$, $p^3\mid x-1$. Since the two factors are coprime and $p\mid x-1$, every prime dividing $x^{r-1}+\cdots+1$ occurs there with the same exponent as in $y^2$. Each such exponent is even, so $x^{r-1}+\cdots + 1$ is a square. But $x$ is even, so $x\neq 3$ and the exception in Lemma 1.2 does not apply. Therefore $x^{r-1}+\cdots+1$ is not a square, which is a contradiction.

Hence, $p\mid x^{r-1}+\cdots+1$ so $p^3\mid x^{r-1}+\cdots+1.$
Since all the other factors in $y^2$ have even multiplicity, $x-1$ is a square.

So, in summary, if $x\not\equiv 1\pmod{r}$ then we must have
\begin{equation}\label{my_fourth_eqn} p^3\mid (x^{r-1}+\cdots+1) \quad\text{and}\quad x-1=u^2.
\end{equation}

Applying the substitution $x\rightarrow-x$ to the above argument (using the second part of Lemma 1.2) gives
\begin{equation}\label{my_fifth_eqn}
\gcd(x+1,x^{r-1}-\cdots+1)=\begin{cases}
      r & x\equiv -1\pmod{r}  \\
      1 & \text{otherwise,} 
   \end{cases}
\end{equation}
and if $x\not\equiv -1\pmod{r}$ then
\begin{equation}\label{my_sixth_eqn} q^3\mid (x^{r-1}-\cdots+1) \quad\text{and}\quad x+1=u^2.
\end{equation}

Since $r\ge 3$, we have $1\not\equiv -1\pmod r$. If $x\not\equiv 1,-1\pmod r$, then by equations \eqref{my_fourth_eqn} and \eqref{my_sixth_eqn} both $x-1$ and $x+1$ are squares, which contradicts Lemma $1.1$. So $x\equiv \pm1\pmod r$. If $x\equiv 1\pmod r$, then $x\not\equiv -1\pmod r$ and equation \eqref{my_sixth_eqn} gives Case A. If $x\equiv -1\pmod r$, then $x\not\equiv 1\pmod r$ and equation \eqref{my_fourth_eqn} gives Case B.
\end{proof}

\begin{theorem1}\label{main_thm}
There are no three consecutive powerful numbers of the form \eqref{my_first_eqn}
with primes $p,q,r$ with $r\equiv 1\pmod{4}$, and positive integers $x,y,z$.
\end{theorem1}
\begin{proof}
Assume towards contradiction that \eqref{my_first_eqn} holds. By Proposition~\ref{setup_prop}, $x$ is even and we are in Case A or Case B. Note that $r\equiv 1\pmod 4$ gives $r\ge 5$.

\texttt{Case A:} $x\equiv 1\pmod{r}$ and $x+1=u^2$.

Here $u$ is odd because $x$ is even. By equation \eqref{my_third_eqn} and Lemma 1.3, we have $\gcd(x-1,x^{r-1}+\cdots+1)=r$, and $r$ divides $x^{r-1}+\cdots+1$ exactly once. In particular, a prime other than $r$ divides at most one of the two factors in
\[(x-1)(x^{r-1}+\cdots+1)=p^3y^2.\]
Now we consider three subcases.

\emph{Subcase $p=r$.} The exponent of $r$ in $r^3y^2$ is odd, and $r$ divides $x^{r-1}+\cdots+1$ exactly once, so $r$ divides $x-1$ to an even power. All other primes dividing $x-1$ do not divide $x^{r-1}+\cdots+1$, so they divide $x-1$ to the same even power to which they divide $y^2$. Hence $x-1$ is a square. Since $x+1$ is also a square, this contradicts Lemma 1.1.

\emph{Subcase $p\neq r$ and $p\mid x^{r-1}+\cdots+1$.} Then $p\nmid x-1$, so every prime other than $r$ divides $x-1$ to an even power. The exponent of $r$ in $p^3y^2$ is even, and $r$ divides $x^{r-1}+\cdots+1$ exactly once, so $r$ divides $x-1$ to an odd power. Hence $x-1=rv^2$ for some integer $v$, and $v$ is odd since $x-1$ is odd. We have
\[u^2-rv^2=2. \]
Since $u,v$ are odd, $u^2\equiv v^2\equiv 1\pmod 8$, so $1-r\equiv 2\pmod 8\implies r\equiv 7\pmod 8$, contradicting $r\equiv 1\pmod 4$.

\emph{Subcase $p\neq r$ and $p\mid x-1$.} Then $p\nmid x^{r-1}+\cdots+1$, so every prime other than $r$ divides $x^{r-1}+\cdots+1$ to an even power, and $r$ divides it exactly once. Hence $x^{r-1}+\cdots+1=rv^2$ for some integer $v$. Since $x$ is even and $r>3$, this contradicts Lemma 1.5.

\texttt{Case B:} $x\equiv -1\pmod{r}$ and $x-1=u^2$.

We have $u$ is odd, so $x=u^2+1\equiv 2\pmod 8$. Then since $x^2\equiv 4$ and $x^3\equiv 0\pmod 8$,
\[x^{r-1}-x^{r-2}+\cdots+1\equiv 4-2+1\equiv 3\pmod 8. \]
By equation \eqref{my_fifth_eqn} and Lemma 1.4, $\gcd(x+1,x^{r-1}-\cdots+1)=r$, and $r$ divides $x^{r-1}-\cdots+1$ exactly once. Now we have the same subcases as before:

\emph{Subcase $q=r$.} The argument in Case A with $x-1$ and $x+1$ swapped gives that $x+1$ is a square. Since $x-1$ is also a square, this contradicts Lemma 1.1.

\emph{Subcase $q\neq r$ and $q\mid x^{r-1}-\cdots+1$.} As in Case A, $x+1=rv^2$ with $v$ odd. Then $r\equiv rv^2=x+1\equiv 3\pmod 8$, which contradicts $r\equiv 1\pmod 4$.

\emph{Subcase $q\neq r$ and $q\mid x+1$.} As in Case A, $x^{r-1}-\cdots+1=rv^2$, and $v$ is odd. Then $r\equiv rv^2=x^{r-1}-\cdots+1\equiv  3\pmod 8$, which contradicts $r\equiv 1\pmod 4$.
\end{proof}

\textbf{Remark.} For $r\equiv 5\pmod 8$ there is a simpler argument that does not need the subcases or Lemma 1.5. In Case A, $u^2=x+1\equiv 2\pmod r$, but $\left(\tfrac{2}{r}\right)=-1$. In Case B, $u^2=x-1\equiv -2\pmod r$, but $\left(\tfrac{-2}{r}\right)=\left(\tfrac{-1}{r}\right)\left(\tfrac{2}{r}\right)=-1$.

\begin{maincor}
Let $n\geq 3$ be an integer divisible by $3$ or by a prime $r\equiv 1\pmod 4$. Then there are no three consecutive powerful numbers of the form
\[x^n-1=p^3y^2,\qquad x^n,\qquad x^n+1=q^3z^2,\]
with primes $p,q$ and positive integers $x,y,z$.
\end{maincor}

\begin{proof}
Let $r$ be a prime divisor of $n$ such that $r=3$ or $r\equiv 1\pmod 4$. Now write $n=rm$ and $X=x^m$. Then $X^r=x^n$, so the desired result follows from Chan's theorem \cite{chan} when $r=3$ and from Theorem~\ref{main_thm} if $r\equiv 1\pmod{4}$.
\end{proof}

\section[Other primes (r congruent to 3 modulo 4)]{Other primes ($r\equiv 3\pmod{4}$)}

For $r\equiv 3\pmod 4$ with $r>3$ we cannot prove that there are no solutions. However, four out of the six cases from Theorem~\ref{main_thm} are still impossible, and for each residue of $r$ mod $8$ only one subcase remains possible. So any solution must satisfy one of the Pell equations $u^2-rv^2=\pm 2$, as described in Proposition~\ref{pell_prop}. These subcases remain open. At the end of the section we state the full claim for $r\equiv 3\pmod{4}$ as a conjecture. By Proposition~\ref{pell_prop}, it is equivalent to ruling out the two remaining subcases.

Before proving the proposition, we need one more lemma. It rules out a subcase in Case B, similar to how Lemma 1.5 does it for A.

\begin{lemma}\label{plus_lemma}
Let $r>3$ be a prime with $r\equiv 3\pmod 4$, and let $x$ be a positive integer with $x\equiv 2\pmod 4$. Then
\[x^{r-1}-x^{r-2}+\cdots-x+1= rv^2\]
has no solutions in integers $v$.
\end{lemma}
\begin{proof}
Write $\Psi=x^{r-1}-x^{r-2}+\cdots+1$ and suppose $\Psi=rv^2$. Then $x^r+1=(x+1)\Psi$, $x^r+1\equiv x+1\pmod{r}$ by Fermat's Little Theorem, and $r\mid \Psi$ so
\[x+1\equiv x^r+1=(x+1)\Psi\equiv 0\pmod{r},\]
hence $x\equiv -1\pmod{r}$.

Let $M=x^2+x+1$. We will use these four facts:
\begin{itemize}
\item[(i)] Since $x\equiv 2\pmod 4$, we have $M\equiv 2^2+2+1\equiv 3\pmod 4$.
\item[(ii)] Since $x\equiv -1\pmod r$, we have $M\equiv (-1)^2+(-1)+1\equiv 1\pmod r$.

\item[(iii)] Also, $x(x+1)\equiv -1\pmod M$, so $x$ and $x+1$ are invertible.
\item[(iv)] Finally, $x^3\equiv 1\pmod M$.
\end{itemize}

Since $r>3$ is prime, we consider the following cases:
\begin{itemize}
\item If $r\equiv 1\pmod{3}$, then $x^r\equiv x\pmod M$ by (iv), so
\[(x+1)\Psi=x^r+1\equiv x+1\pmod{M}\overset{\text{(iii)}}{\implies}\Psi \equiv 1\pmod{M}.\]

\item If $r\equiv 2\pmod{3}$, then $x^r\equiv x^2\pmod M$ by (iv), so
\[(x+1)\Psi=x^r+1\equiv x^2+1\equiv -x\pmod{M}.\]
Now multiply both sides by $-x$ and use (iii) to get $\Psi \equiv x^2\pmod{M}$.

\end{itemize}

Either way, $\Psi$ is congruent to a square that is coprime to $M$, so $\left(\tfrac{\Psi}{M}\right)=1$. Also note that $\gcd(\Psi,M)=\gcd(v,M)=\gcd(r,M)=1$. Therefore, 
\[1 = \left(\tfrac{\Psi}{M}\right) = \left(\tfrac{r}{M}\right)\left(\tfrac{v}{M}\right)^2 = \left(\tfrac{r}{M}\right).\]

But we assumed $r\equiv 3\pmod 4$ and $M\equiv 3\pmod 4$ by (i), so by quadratic reciprocity for Jacobi symbols and (ii),
\[\left(\tfrac{r}{M}\right)=-\left(\tfrac{M}{r}\right)=-\left(\tfrac{1}{r}\right)=-1,\]
which is a contradiction.
\end{proof}

\begin{prop}\label{pell_prop}
Let $r>3,\ r\equiv 3\pmod 4$ be a prime and suppose \eqref{my_first_eqn} is true.

\begin{itemize}
\item If $r\equiv 7\pmod 8$, then we are in Case A, and $x+1=u^2,\  x-1=rv^2$ for odd $u,v$ such that
\[u^2-rv^2=2.\]

\item If $r\equiv 3\pmod 8$, then we are in Case B, and $x-1=u^2$, $x+1=rv^2$ for odd $u,v$ such that
\[u^2-rv^2=-2.\]

\end{itemize}

\end{prop}

\begin{proof}
By Proposition~\ref{setup_prop} we are in Case A or Case B. In Theorem~\ref{main_thm}, we arrived at the subcases without any assumption about $r\pmod 4$; that was only used to get the final contradictions. So the same subcases
apply here, and now we check which of them give contradictions.

In Case A, the subcase $p=r$ contradicts Lemma 1.1, and the subcase $p\neq r$, $p\mid x-1$ contradicts Lemma 1.5. The remaining subcase gives $x-1=rv^2$ and $u^2-rv^2=2$ with $u,v$ odd, which forces $r\equiv 7\pmod 8$.

In Case B, we have $x\equiv 2\pmod 8$. The subcase $q=r$ contradicts Lemma 1.1. In the subcase $q\neq r$, $q\mid x+1$, we have $x^{r-1}-\cdots+1=rv^2$ and
$x\equiv 2\pmod 4$, contradicting Lemma~\ref{plus_lemma}. The last subcase gives $x+1=rv^2$, $u^2-rv^2=-2$ with $u,v$ odd. So $u^2\equiv v^2\equiv 1\pmod 8$ and hence $r\equiv 3\pmod 8$.

So Case A requires $r\equiv 7\pmod 8$ and Case B requires $r\equiv 3\pmod 8$.
\end{proof}

\medskip

The Pell equations $u^2-rv^2=\pm 2$ can have infinitely many solutions. For example, $u^2-7v^2=2$ has the solution $(u,v)=(3,1)$, which gives $x=8$, and $u^2-11v^2=-2$ has the solution $(u,v)=(3,1)$, which gives $x=10$. Each solution produces infinitely many more solutions to the Pell equation. However, these solutions do not need to satisfy the other conditions, so the Pell equations provide necessary but not sufficient conditions for the existence of a triple.

\medskip

We end with an open problem.
\begin{conj}\label{general_conj}
For every prime $r\equiv 3\pmod 4$, there are no three consecutive powerful numbers of the form
\[x^r-1=p^3y^2,\quad x^r,\quad x^r+1=q^3z^2\]
with primes $p,q$ and positive integers $x,y,z$.
\end{conj}
The case $r=3$ was proved by Chan \cite{chan}. This paper proves the statement for all primes $r\equiv 1\pmod 4$, and for $r\equiv 3\pmod 4,\ r>3$ reduces Conjecture~\ref{general_conj} to the remaining subcases in Proposition~\ref{pell_prop}.

\section*{Declaration of AI Use}
I used Claude to help me find Cohn's Lemma~2.2 \cite{cohn}, which I use in Case~A of Theorem~\ref{main_thm}. I also used ChatGPT to translate a source on Ljunggren's theorem from Norwegian to English.

\end{document}